\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,64,79}
\newcommand{\runningtitle}{Selecting a Critical Core}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={The Exact Computational Cost of Selecting a Critical Core},
  pdfsubject={Computation of multilinear theories at a prescribed growth rate},
  pdfkeywords={Algebra length, multilinear identities, critical cores, Turing jump, symbolic dynamics}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{mapsto}{21A6}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{nequivalence}{2262}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{intersectiontext}{22C2}
\fi
\newcommand{\CC}{\mathcal C}
\newcommand{\UU}{\mathcal U}
\newcommand{\VV}{\mathcal V}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Lang}{\mathcal L}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\lgm}{\log_2}
\newcommand{\cP}{\mathcal P}
\newcommand{\nt}{\operatorname{NonId}}
\begin{document}
\title{\textbf{The Exact Computational Cost\\[3pt] of Selecting a Critical Core}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let \(M(B)\) be the greatest length needed to span a finite-dimensional
algebra in an identity class from a generating subspace of codimension
at most \(B\). A critical core is a minimal subclass retaining the
exponential rate of \(M\). We ask for the full multilinear theory of
one core. Over finite fields and computably presented algebraically
closed fields, a computably enumerable parent admits a selection
using one Turing jump above the positive rate. For every right-c.e.\
rate in \((0,1]\) we construct a decidable parent with computable
finite maxima and a unique core attaining this bound. Even enumerating
a polynomial basis on finite models requires the jump degree.
At a fixed computable rate \(\theta\), the possible degrees of unique
cores are exactly the computably enumerable degrees. More generally,
we classify all finite lists of core degrees up to truth-table
equivalence. Every admissible list occurs with the same exact profile
\(M(B)=2^{\lceil\theta B\rceil}\) for the parent and all its cores.
\end{abstract}

\section{The selection problem}\label{sec:intro}

Consider a class in which the greatest length needed to generate an
algebra doubles with every extra dimension. Suppose that we can decide
every multilinear identity of the class. We may want to discard as
many algebras as possible while preserving the exponential rate.
If there is a unique minimal choice, can we still decide its identities?

The answer can already encode the halting problem. We construct a
parent and a unique core with the same maximum length \(2^B\) for
every allowance \(B\) of extra dimensions. Yet there is a computable
sequence of multilinear polynomials \(f_e\) satisfying
\[
 f_e\text{ fails in the core}\quad\Longleftrightarrow\quad
 \text{machine }e\text{ halts on input }e.
\]
The distinction persists when we allow a different polynomial
description of the very same finite models.

\subsection{Classes, rates and outputs}

Fix a field \(K\) and a finite nonempty signature of multilinear
operations of arities \(2\) to \(r\), without constants or designated
units. A binary signature has only arity two. A word is an ordered
operation tree. Its length counts its leaves. A multilinear polynomial
of degree \(d\) is a linear combination of words using the same
\(d\) named variables exactly once each in any order. A \emph{class}
consists of all finite-dimensional models of a possibly infinite list
of such identities of degrees at least two. Subclasses are identity
classes in the same signature over the same field.

For an algebra \(D\) generated by a subspace \(S\) of dimension
\(k\ge1\), let \(L(D,S)\) be the least \(l\) for which the values on
\(S\) of words of length at most \(l\) span \(D\). For a class \(\VV\)
write
\begin{align*}
 \Lambda_\VV(N,k)&=\max\{L(D,S):D\in\VV,\ \dim D\le N,\ \dim S=k\},\\
 M_\VV(B)&=\max_{k\ge1}\Lambda_\VV(k+B,k),\qquad
 \sigma(\VV)=\lim_{B\to\infty}\frac{\lgm M_\VV(B)}{B}.
\end{align*}
The maxima range over generating pairs, with \(N\ge k\) and
\(B\in\NN=\{0,1,\ldots\}\). We justify the maxima and limit in
Section~\ref{sec:upper}. For \(\theta=\sigma(\VV)>0\), a
\emph{critical core} of \(\VV\) is an inclusion-minimal subclass of
rate \(\theta\). Minimality ranges over \emph{all} such subclasses,
including those without effective presentations.

In computability statements the field is fixed, with computable
arithmetic, equality and a computable listing of its elements.
A finite field is given by its full table. We list without repetition
the multilinear polynomials of degrees \(d\ge2\) on canonical variables,
using canonical coefficient codes. Degree one would add only trivial
queries, since every class contains nonzero algebras with zero products.
We identify the theory \(\Id(\UU)\) of a class \(\UU\) with the
characteristic sequence of its identities in this list. Its complement
\(\nt(\UU)\) consists of nonidentities. A computably enumerable (c.e.)\
parent is given by an enumerator for a defining list. Selection must
answer every question for one and the same core \(\CC\).

Write \(A'=\{e:\Phi_e^A(e)\text{ halts}\}\) for the Turing jump
and \(0',0''\) for the first two jumps of the computable degree.
A name for a real gives rationals within \(2^{-n}\) on input \(n\).
The intrinsic degree of the real is the least Turing degree computing
a name. For a fixed non-dyadic real one can recover the binary digits by
strict comparisons. Dyadic reals have computable expansions. A
particular name can carry extra information. A real is right-c.e. if
it is the limit of a computable decreasing sequence of rational upper
bounds, allowing repetitions.

\subsection{Main results}

\begin{theorem}[Selection]\label{th:upper}
Let \(K\) be a finite field or a computably presented algebraically closed field.
Let \(\VV\) be a c.e.\ parent of positive rate \(\theta\).
Given an index for an \(A\)-computable name of \(\theta\), one can
select a core whose theory is truth-table reducible to \(A'\),
uniformly in the input indices. Without a supplied name, \(0''\)
suffices. If the core is unique, its nonidentities are c.e.\ in \(A\).
If the parent is itself critical, its theory is decidable in \(A\).
\end{theorem}

A truth-table reduction computes the finite list of queries for
each output bit and the Boolean rule combining the answers before
receiving any answer. We write \(\equiv_{\rm tt}\) for reducibility
both ways. A truth-table degree is a class under this equivalence.
The rate name is an input promise. The procedure assumes its correctness.

\begin{theorem}[Sharpness at every binary rate]\label{th:sharp}
Fix \(a\ge1\) integral. A single finite signature of binary operations
works for every right-c.e.\ \(\theta\in[1/(a+1),1/a]\).
There is a decidable list of integral multilinear laws defining a
parent \(\VV\) of rate \(\theta\) with a unique critical core \(\CC\)
over every field. All the maxima
\(\Lambda_\VV(k+B,k)=M_\VV(B)\) are computable.
Over every computable field the parent theory is decidable and
\[
   \nt(\CC)\equiv_m b',\qquad
   \deg_T\Id(\CC)=(\deg_T\theta)',
\]
where \(b\) is a chosen binary expansion of \(1/\theta-a\) in fractional bits and
\(\equiv_m\) denotes many-one equivalence. An oracle can enumerate
a polynomial basis for \(\CC\) on finite-dimensional models if and
only if it computes \(b'\).
\end{theorem}

Here a polynomial basis is any defining list of polynomial identities
in the signature, allowing repeated variables and mixed degrees.
The reduction \(U\le_m V\) means that a computable function \(g\)
satisfies \(n\in U\) exactly when \(g(n)\in V\). Thus a single
polynomial suffices for each halting question.

\needspace{10\baselineskip}
\begin{theorem}[Finite families at a fixed profile]\label{th:degrees}
Fix a computable \(0<\theta\le1\) and a field as in
Theorem~\ref{th:upper}. As \(\VV\) ranges over c.e.\ binary parents
of rate \(\theta\) with finitely many cores, the multisets
\[
 \bigl\{\!\bigl\{\,\deg_{\rm tt}\Id(\CC):
       \CC\text{ is a critical core of }\VV\,\bigr\}\!\bigr\}
\]
are exactly the nonempty finite multisets of truth-table degrees
of c.e.\ sets. The same classification holds for Turing degrees.
In particular, a unique core can have any c.e.\ Turing degree and no
other degree.

All realizations use one fixed signature for this \(\theta\), have
decidable parent theories over every computable field and satisfy
\begin{equation}\label{eq:exact}
   \Lambda(k+B,k)=M(B)=2^{\ceil{\theta B}}
   \qquad(k\ge1,\ B\ge0)
\end{equation}
for the constructed parent and all its same-rate subclasses.
\end{theorem}

For example, take \(\theta=2/3\) and a single parent with exactly
two cores, one of computable degree and one of halting degree.
The parent and both cores agree at every budget.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Allowance \(B\) & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
\(M(B)\) for the parent and both cores & 1 & 2 & 4 & 4 & 8 & 16 & 16\\
\bottomrule
\end{tabular}
\end{center}
The profile in \eqref{eq:exact} therefore cannot distinguish a
computable core from one of degree \(0^{\prime}\). The proof gives a more general
description of whole spaces of core theories
(Theorem~\ref{th:graph}). The lower bounds allow infinite decidable
lists. We make no claim of finite presentability for those parents.

\subsection{What the selection problem adds}

The length filtration is related to the characteristic sequences used
by Guterman and Kudryavtsev for nonassociative algebras
\cite{GK20}. We use the excess-dimension profile of \cite{Li1}.
Existence and structural descriptions of critical cores are treated
in \cite{Li2,Li4}. Here the output is a complete theory, so even a
description that singles out one core uniquely can leave a genuine
computational problem.

The upper bound uses classical principles. Dzhafarov and Mummert
\cite{DM} study maximal extensions for properties of finite character.
Jeandel \cite[Theorems 5 and 7]{Jeandel} obtains enumeration reductions
from maximality in closure spaces. In the present problem the key
input to these principles is that a strict decrease of rate has a
finite witness that can be recognized with the rate oracle. We give
the argument directly, including the uniform selection procedure.

The closest symbolic precedent is Jeandel and Vanier
\cite[Lemma~5.5]{JV13}. From a nonempty effective one-dimensional
subshift they select a minimal subsystem with language computable in
\(0'\), by successively testing whether a word can be forbidden.
They also explain the sharpness of that bound using Ballier and
Jeandel's construction \cite[Theorem~3.3]{BJ} of long recurrence
times. The level \(0'\) and the use of delayed markers thus have
precedents. Here the admissibility test must preserve an optimum over
all algebraic subclasses. We realize the jump of the rate itself,
with a unique optimizing core and a lower bound for arbitrary
polynomial presentations.

For further connections between minimality and computable languages,
see \cite{JV,AH}. McCarthy \cite{McCarthy} studies
enumeration degrees, and Hochman and Vanier \cite{HV} study Turing
degrees of points within a minimal system. A single point with dense
orbit lets us enumerate its words. Deciding absence is a separate
task. We need the characteristic sequence of the language of a
selected subsystem and must also recover that subsystem from arbitrary
rate-preserving algebraic subclasses. The effective optimization of
invariant averages and measures studied by Gayral and Hoyrup
\cite{GH} gives another useful comparison. For our examples one must
recognize which cylinders meet a minimizing support. Arbitrarily
small positive masses matter for that question.

The role of Sections~\ref{sec:chains} and~\ref{sec:recover} is to establish the link
between algebras and words. The two constructions then use the link
in different ways. In Section~\ref{sec:jump} the cost of a word
selects the oracle whose jump is to be recovered. In
Section~\ref{sec:graph} the cost is fixed independently of the
information carried by the words. The distinction between a
computable parameter and a decidable theory is illustrated by the
opening example. The stronger conclusion is a uniform description
of both directions by truth tables, which permits a classification
with multiplicities and a sharp bound on recognizing the set of
possible theories.

\section{A finite test for losing rate}\label{sec:upper}

We first turn the infinite growth condition into a family of finite
obstructions. The direction of approximation will matter. For a set
\(E\) of polynomials, let \(\VV[E]\) impose the additional laws
\(f=0\) for \(f\in E\).

\begin{lemma}[Length filtration]\label{lem:budget}
For every class, \(1\le M(B)\le r^B\) and
\(M(B+C)\le M(B)M(C)\). In computing \(M(B)\) one may take
\(1\le k\le r^B\). In particular
\[
 \sigma=\inf_{B\ge1}B^{-1}\lgm M(B).
\]
\end{lemma}
\begin{proof}
Let \(F_i\) be the span through length \(i\), with \(F_0=0\).
In \(G=\bigoplus_i F_i/F_{i-1}\) every defining identity survives.
Indeed, on homogeneous inputs take representatives and project the
identity to the degree equal to the sum of their degrees. Multilinearity
then treats all inputs. The algebra \(G\) is generated by \(G_1=S\),
has the original dimension and has top occupied degree \(L(D,S)\).
Some evaluation of a word of that degree is nonzero in \(G\),
since shorter words do not span. Conversely, in a graded algebra
generated in degree one the length from its first component equals
its highest occupied degree.

Order a homogeneous basis by degree, beginning with \(S\). Each
occupied degree above one is a sum of at most \(r\) earlier occupied
degrees, by generation. Thus the top is at most \(r^B\). Zero products
give length one, so the bounded integer maxima exist. The subalgebra
of \(G\) generated by the leaves of a nonzero top word has the same
top, at most \(r^B\) generators and no increase in dimension above
degree one. This proves the restriction on \(k\).

For a pair of excess dimension \(b\le B+C\), keep the first
\(k+j\) basis vectors with \(j=\min(b,B)\).
The span of the omitted vectors is an ideal, even for a cut through
one component, since all products strictly increase degree.
The quotient still has its first \(k\) generators, so the retained
degrees are at most \(M(B)\). In \(G\) enlarge the generating space
to the span of the retained vectors. The remaining excess is at
most \(C\). Substituting expressions of length at most \(M(B)\)
for these new generators gives the product bound. Apply subadditivity
to \(\lgm M\).
\end{proof}

\begin{lemma}[Approximation from above]\label{lem:drop}
For a list \(R\) of multilinear identities, denote its class by
\(\VV_R\). For every \(B\) some finite \(R_0\subseteq R\) gives
\(M_{\VV_{R_0}}(B)=M_{\VV_R}(B)\). In the field settings of
Theorem~\ref{th:upper}, for a c.e.\ list \(R\) with finite stage
contents \(R_s\) we have, uniformly for finite \(E\),
\begin{equation}\label{eq:inf}
 \sigma(\VV_R[E])=\inf_{s\ge0,\,B\ge1}
 \frac{\lgm M_{\VV_{R_s\cup E}}(B)}{B},
\end{equation}
where the integers on the right are computable.
\end{lemma}
\begin{proof}
Put \(D=r^B\). For each \(2\le d\le D\), rename variables
canonically and take finitely many degree-\(d\) laws from \(R\)
spanning its degree-\(d\) laws. This is possible because the raw
tree space at fixed degree on fixed variables is finite-dimensional.
Write \(R_0\) for their union. Take a maximizing pair for \(R_0\)
and pass to its graded algebra. The top degree is at most \(D\).
Every higher law vanishes automatically, since each input has
positive degree. All the remaining laws hold by linearity. This
gives a pair for \(R\) of the same length, proving equality by
monotonicity. No effective stage of stabilization is asserted.

Only \(1\le k\le r^B\) and \(k\le n\le k+B\) need be tested.
By a basis change fix the generating subspace to the first \(k\)
directions. Treat the structure constants as indeterminates. Each
law gives polynomial equations by evaluation on all tuples of basis
vectors. Multilinearity makes this sufficient even over finite fields.
For a finite list, form the matrices of all word values on the first
\(k\) basis vectors through each length up to \(r^B\).
Full rank at the last length tests generation. Rank below \(n\)
through length \(l-1\) tests whether a generating pair needs length
at least \(l\). These rank conditions are finite Boolean combinations
of polynomial equations, via minors. Enumerate the tables over a
finite field. Over a computable algebraically closed field, eliminate
inequalities \(g\ne0\) by adjoining \(ug=1\) with fresh variables.
Decide each conjunction by the Nullstellensatz and a unit ideal test
using a Gr\"obner basis. Thus finite maxima are computable.
Stabilization and Lemma~\ref{lem:budget} give \eqref{eq:inf}.
\end{proof}

\begin{lemma}[Identity enumeration]\label{lem:id}
Over any computable field the full multilinear theory of a c.e.\
parent is c.e., uniformly. It suffices to have a c.e.\ list of
arbitrary polynomial identities, provided its finite-dimensional
models form a class as defined in Section~\ref{sec:intro}.
\end{lemma}
\begin{proof}
Fix a degree-\(d\) query \(f\). Use the free tree algebra \(F\)
on \(d\) generators truncated above degree \(d\). It is finite-dimensional.
For any list \(R\) let \(J_R\) be the ideal of \(F\) generated by all
evaluations of \(R\) in \(F\). Then \(F/J_R\) satisfies \(R\), as
inputs lift through the quotient. When \(R\) is c.e., so is membership
in \(J_R\). Enumerate evaluations on all tuples of vectors, insert
them into all one-hole tree contexts with arbitrary other inputs, and
test successive finite spans. The empty context is included.

First take a defining multilinear list \(L\), without assuming
effectivity. In forming \(J_L\) it suffices to substitute trees.
The resulting vectors are homogeneous. Every nonzero one of degree
\(d\) is an untruncated consequence because all subtree degrees
are at most the total. Consequently \(f\) is an identity if and only
if its value on the generators lies in \(J_L\). One implication uses
\(F/J_L\) as a finite model and the other uses the degree-\(d\)
consequences just described.

Now let \(R\) be the given polynomial list with the same finite
models. Each of \(F/J_R\) and \(F/J_L\) satisfies both lists.
Evaluating in these quotients gives \(J_L\subseteq J_R\) and
\(J_R\subseteq J_L\), respectively. Thus the effective test uses
\(J_R\) and does not require an index for \(L\).
\end{proof}

\subsection{Why one jump suffices}

Fix the input of Theorem~\ref{th:upper}, and use the list \(g_0,g_1,\ldots\)
of multilinear polynomials of degrees at least two. Identify a set of indices with the corresponding
laws. Call a finite set \(E\) \emph{bad} if
\(\sigma(\VV[E])<\theta\). Bad sets are c.e.\ in \(A\). Indeed,
look for a rational upper bound in \eqref{eq:inf} strictly below a
rational lower approximation to \(\theta\). Compute both to increasing
precision. A true strict inequality eventually has such a witness. There is no
need to decide equality between two real numbers.

\begin{proposition}\label{pr:max}
The sets of additional identities preserving the rate form the
hereditary, effectively closed family relative to \(A\)
\[
 \HH=\{S\subseteq\NN:\text{no finite }E\subseteq S\text{ is bad}\}.
\]
Its maximal elements are exactly the core theories. They form an
effective \(G_\delta\) relative to \(A\) in the space of characteristic
sequences.
\end{proposition}
\begin{proof}
A strict drop for an arbitrary \(S\) has a witness at some budget
by Lemma~\ref{lem:budget}. The finite stabilization assertion of
Lemma~\ref{lem:drop} applied to all the laws produces a finite witness
inside \(S\), keeping the parent laws. The converse is monotonicity.
Any \(S\in\HH\) can be extended to a maximal member by trying every
remaining index once and keeping it if feasible. Every finite subset
of the union is feasible, and a rejected index stays impossible.

For a maximal \(S\), every identity of \(\VV[S]\) is already in
\(S\), since adding it leaves the models unchanged. A proper subclass
satisfies an additional identity, hence loses rate. Conversely, a
strict feasible extension of a core theory would give a proper subclass
of the same rate. Finally, in addition to feasibility require for
each \(i\) that
\[
 i\in S\quad\text{or}\quad
 \exists E\subseteq S\text{ finite with }E\cup\{i\}\text{ bad}.
\]
Each requirement is effectively open in \(A\). Feasibility itself is
an intersection of uniformly given clopen tests by stages.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Start from the empty set and perform the extension in increasing
order. At step \(i\), test the accepted indices together with \(i\)
for badness. The jump \(A'\) decides each such test. To determine
bit \(i\) one can submit in advance the halting questions for all
nonempty subsets of \(\{0,\ldots,i\}\), and then simulate the finite
decisions using the answers. The machine indices use the given name
program and list index, so this is a uniform truth-table reduction.

The rate is right-c.e.\ by \eqref{eq:inf}. A \(0'\) oracle computes
a name by asking whether the rate is strictly below each rational
midpoint in a bisection of \([0,r]\). This gives the asserted \(0''\) bound.

With a unique core \(\CC\), every feasible singleton extends to its
theory. Consequently
\begin{equation}\label{eq:single}
 g_i\in\nt(\CC)\quad\Longleftrightarrow\quad \{i\}\text{ is bad}.
\end{equation}
If \(\VV\) itself is critical, it is its own unique core.
Run the test in \eqref{eq:single} and the enumeration of
Lemma~\ref{lem:id} in parallel to decide its theory.
\end{proof}

Lemma~\ref{lem:id} also allows a c.e.\ polynomial presentation
under the stated promise, since the enumerated multilinear theory
defines the parent. All the arguments relativize. In particular, if
an oracle computes the rate and enumerates a polynomial basis for
a core over one of the fields of Theorem~\ref{th:upper}, that oracle
decides the core theory. The field restriction enters only in finite feasibility. For a general
computable field, adjoining an oracle for solvability of finite systems
of polynomial equations over that field to \(A\) before taking the
jump gives the same selection argument.

\subsection{Finite observations and isolated cores}

A finite observation prescribes membership for finitely many indices
and nonmembership for finitely many others. It defines a cylinder
in \(2^\NN\). A theory is isolated among the cores if one such
cylinder singles it out.

\begin{proposition}\label{pr:dense}
Under the hypotheses of Theorem~\ref{th:upper} there is a dense
sequence of core theories, uniformly truth-table reducible to \(A'\),
each truth-table equivalent to a set c.e.\ in \(A\).
For every isolated core \(\CC\), the set \(\nt(\CC)\) is itself
c.e.\ in \(A\).
\end{proposition}
\begin{proof}
Let \(S\) be a core theory satisfying a finite observation.
For each required negative answer \(i\), maximality supplies a
finite \(E_i\subseteq S\) such that \(E_i\cup\{i\}\) is bad.
Take the union \(F\) of these witnesses and the required positive
indices. Every feasible superset of \(F\) meets the observation.
If the observation isolates \(S\), then
\[
  i\notin S\quad\Longleftrightarrow\quad F\cup\{i\}\text{ is bad},
\]
since every feasible set extends to a maximal one. The finite
\(F\) may be built into the enumerator. This need not give a
uniform way to find \(F\) from an isolating observation.

For each finite \(F\), feasible or otherwise, put its indices first
in increasing order, followed by all remaining indices in increasing
order. Run the greedy procedure in this order. The outputs are
uniformly truth-table reducible to \(A'\), and they form a dense
sequence since every feasible \(F\) is accepted in full when tried
first.

For clarity we give the usual extremal-path argument
\cite[Theorem~3]{JS}, \cite[\S1.8]{Nies}.
In the permuted order let \(z\) be the greedy output. It is the
lexicographically greatest feasible sequence, with \(1\) preferred.
Consider its upper cut of strings
\[
   U_z=\{\tau\in2^{<\NN}:\tau>_{\rm lex}z\!\upharpoonright |\tau|\}.
\]
Membership of \(\tau\) says that every string of that length at
least as large as \(\tau\) has a bad
set of one-positions in the chosen order. Indeed a finite set of
one-positions is feasible precisely when that string followed by zeros
is feasible. This finite
conjunction is c.e.\ in \(A\). From \(z\) we can test a string by
querying the corresponding prefix. Conversely the greatest string
of each length outside \(U_z\) is that prefix, found by querying
all strings of the length at once. This gives truth-table equivalence,
also after undoing the computable permutation.
\end{proof}

When the rate is computable, every isolated core therefore has the
truth-table degree of a c.e.\ set. In particular this holds for
every member of a finite family. Neither the degree assertion nor
density says that the theory itself is c.e.

\section{Encoding words by finite algebras}\label{sec:chains}

Let \(Q\) be a finite alphabet with positive integral costs \(a_i\),
\(i\in Q\). A language \(T\) of nonempty finite words is
\emph{factorial} if it contains every nonempty consecutive factor
of any of its words. Assume it has arbitrarily long words. Write
\(X_T\subseteq Q^\ZZ\) for the sequences all of whose finite blocks
belong to \(T\). This is a nonempty subshift, that is, a closed
shift-invariant set for the two-sided shift, by taking limits about
the centers of long words. The language \(\Lang(X_T)\) of blocks
occurring in its points can be strictly smaller than \(T\).
We keep this distinction throughout.

\subsection{The operations and the identity test}

Use binary symbols \(\mu_{ij;u,v,w}\), where \(i,j\in Q\),
\(1\le u\le a_j\), \(1\le v,w\le a_i\).
For \(z=i_0\cdots i_h\) let \(C(z)\) have basis
\(e_{s,v}\) with \(0\le s\le h\) and \(1\le v\le a_{i_s}\).
Its entire nonzero table is
\begin{equation}\label{eq:table}
 \mu_{i_s i_{s+1};u,v,w}(e_{s,v},e_{s,w})=e_{s+1,u}
 \qquad (0\le s<h).
\end{equation}
Each operation asks for two coordinates at one level and supplies a
coordinate at the next. If \(z'\) is a factor of \(z\), its table is
a subquotient, obtained by truncating above the factor and keeping its
levels. The class \(\cP_T\) is defined by all multilinear laws common
to \(C(z)\), \(z\in T\). For a nonempty subshift \(Y\) put
\(\CC_Y=\cP_{\Lang(Y)}\).

\begin{lemma}[Records of monomials]\label{lem:record}
There is a list defining \(\cP_T\) using only zero monomials and
differences of two monomials, decidable from \(T\).
Over a computable field, \(\Id(\cP_T)\) is decidable from \(T\),
uniformly by finite queries.
\end{lemma}
\begin{proof}
Let \(h\) be the maximum depth of a leaf, with the root at depth
zero. A vertex of depth \(d\) labelled by a symbol \(i\to j\)
prescribes the letters \(i,j\) at positions \(h-d-1,h-d\).
A deepest path specifies a whole word \(z\) of length \(h+1\).
Declare the monomial zero if any prescription conflicts, if an
internal output coordinate differs from the coordinate requested by
its parent, or if \(z\notin T\). Otherwise record
\[
   \bigl(z,\ u_{\rm root},\ (d_x,c_x)_{x}\bigr),
\]
where \(d_x\) is the depth of variable \(x\) and \(c_x\) its
requested coordinate. On basis inputs a nonzero evaluation ending
at level \(s\) needs a copy of \(z\) ending there, and the input
for \(x\) must be \(e_{s-d_x,c_x}\). These conditions suffice by
\eqref{eq:table}. This proves the asserted zero laws and equality
within each record.

To separate a record evaluate on \(C(z)\) with
\(x=e_{h-d_x,c_x}\), and take the coefficient of \(e_{h,u_{\rm root}}\).
Any monomial contributing to this coefficient must use precisely
these depths and coordinates, hence has the same height and the same
prescribed word. The coefficient is exactly the sum of coefficients
in this record. A polynomial is therefore an identity precisely if
all such sums vanish. The listed laws imply every such cancellation
by linearity, in arbitrary characteristic.
\end{proof}

\begin{lemma}[Single polynomial tests]\label{lem:comb}
For \(z=i_0\cdots i_h\), \(h\ge1\), set \(p_0=x_0\) and
\(p_j=\mu_{i_{j-1}i_j;1,1,1}(p_{j-1},x_j)\) for \(1\le j\le h\).
Write \(p_z=p_h\). For every finite set \(D\) of distinct words of
the same length at least two,
\begin{equation}\label{eq:comb}
 \sum_{z\in D} p_z\in\nt(\cP_T)
 \quad\Longleftrightarrow\quad D\cap T\ne\varnothing .
\end{equation}
In particular \(C(z)\in\cP_T\) exactly when \(z\in T\) for
\(|z|\ge2\).
\end{lemma}
\begin{proof}
Each left comb has its indicated word. For \(z\in D\cap T\),
evaluate on \(C(z)\) with \(x_0=e_{0,1}\) and
\(x_j=e_{j-1,1}\) for \(j\ge1\). Only the term indexed by \(z\)
survives, with coefficient one. If there is no such word,
every term vanishes by Lemma~\ref{lem:record}.
\end{proof}

Thus \(\CC_Y\subseteq\CC_Z\) is equivalent to \(Y\subseteq Z\).
A single letter belongs to a subshift language precisely when some
two-letter right extension belongs. This explains why there is no
need for a one-letter identity test.

\subsection{Exact lengths and the role of the two endpoints}

Set \(H_T(0)=0\) and define, for \(B\ge1\),
\begin{equation}\label{eq:cost}
 c_T^\circ(n)=\min_{i_0\cdots i_{n+1}\in T}\sum_{j=1}^n a_{i_j},
 \qquad
 H_T(B)=1+\max\{n\ge0:c_T^\circ(n)\le B-1\}.
\end{equation}
Here \(c_T^\circ(0)=0\). For a nonempty subshift \(X\) let
\(m_X\) be the minimum of \(\int a_{x_0}\,d\nu(x)\) over invariant
probability measures on \(X\).

\begin{proposition}\label{pr:profile}
For every \(k\ge1\) and \(B\ge0\),
\[
 \Lambda_{\cP_T}(k+B,k)=M_{\cP_T}(B)=2^{H_T(B)},\qquad
 \sigma(\cP_T)=1/m_{X_T}.
\]
\end{proposition}
\begin{proof}
Pass to the graded algebra of Lemma~\ref{lem:budget}. For top
degree \(L>1\), take a nonzero monomial evaluation of degree \(L\)
on degree-one inputs. Follow a child of larger degree at every
vertex, breaking ties arbitrarily. In reverse order the degrees are
\[
 1=b_0<b_1<\cdots<b_h=L,\qquad b_j\le2b_{j-1}.
\]
Here \(h\) counts steps on this particular path. Internal type
mismatches and forbidden path words vanish in all tables, hence also
in this model. To see this even for a path shorter than the tree
height, use distinct variables at the leaves and observe that the
path word is a factor of the full prescribed word. Write its letters
as \(i_0,\ldots,i_h\).

Use a fresh variable for each leaf before specializing back to the
chosen inputs. At an interior position \(j\), vary the output coordinate of the
path subtree to obtain \(v_{j,u}\in G_{b_j}\). Freeze the sibling
at the next step and request coordinate \(t\) in the path slot,
leaving all other labels fixed. The resulting linear maps satisfy
\begin{equation}\label{eq:test}
   T_{j,t}v_{j,u}=\delta_{tu} y_{j+1},\qquad y_{j+1}\ne0,
\end{equation}
where \(y_{j+1}\) is the original next value. Indeed, a mismatch
gives zero, and changing a matched output and request together
preserves the record. Thus the \(a_{i_j}\) vectors are independent.
The top costs one more dimension. We obtain
\begin{equation}\label{eq:budget}
  1+\sum_{j=1}^{h-1}a_{i_j}\le B,\qquad L\le2^h\le 2^{H_T(B)} .
\end{equation}

Conversely, for \(B>0\) take a minimizing word in \eqref{eq:cost}
with \(h=H_T(B)\) transitions. In its table the first coordinate
of level zero generates all higher levels. In this subalgebra
quotient the last level down to one coordinate, which is possible
since every product involving that level vanishes. The surviving
levels have degrees \(2^j\) for \(0\le j\le h\),
so the length is \(2^h\). Take a direct sum with \(k-1\) independent
zero-product directions and include them in the generating space.
The excess is unchanged. For \(B=0\) use zero products alone.

Finally \(c_T^\circ(n)/n\to m_{X_T}\). For the upper bound use the
expected cost of an \(n\)-block under any invariant measure.
For the lower bound take minimizing words on a subsequence realizing
the lower limit, extend them arbitrarily in \(Q^\ZZ\), and average
the point masses of their shifts over the \(n\) interior positions.
A weak limit exists along a further subsequence by compactness,
is invariant by telescoping and is supported on \(X_T\). Indeed
each fixed block outside \(T\) can occur only within bounded distance
of an endpoint among the sampled positions. Its integral of the
cost equals the lower limit. The same averaging on an orbit supplies
invariant probabilities on any nonempty subshift, and the minimum
exists by compactness. Since \(m_{X_T}\ge1\), bounding
\(c_T^\circ(n)\) between \((m_{X_T}\pm\varepsilon)n\) for large
\(n\) and inverting \eqref{eq:cost} proves the rate formula.
\end{proof}

\begin{example}\label{ex:transient}
Take letters \(0,1\) of costs \(1,2\). Start with the words of the
constant sequence of ones. Adjoining all factors of \(01\) introduces
a cheap letter but no cheap interior letter, so \(M(2)=2\).
Adjoining instead the factors of \(1001\) gives \(M(3)=8\), whereas
the constant sequence alone gives \(M(3)=4\).
Both enlargements leave the two-sided subshift unchanged.
\end{example}

\section{Recovering chains from arbitrary subclasses}\label{sec:recover}

A classification limited to subclasses already given by words would
not prove uniqueness of a critical core. We show that near-optimal
growth forces actual copies of the tables in a graded model after
taking subquotients.

Call a nonempty subshift \(Y\subseteq X_T\) optimizing if
\(m_Y=m_{X_T}\). Equivalently, \(Y\) supports a minimizing invariant
probability, meaning a probability giving \(Y\) full mass.

\begin{theorem}[Recovery]\label{th:recovery}
A subclass \(\UU\subseteq\cP_T\) has the parent rate if and only if
it contains \(\CC_Y\) for some optimizing \(Y\subseteq X_T\).
The critical cores are exactly the classes \(\CC_Y\) for
inclusion-minimal optimizing subshifts \(Y\).
\end{theorem}
\begin{proof}
The reverse implication follows from Proposition~\ref{pr:profile}.
For the forward implication, take budgets \(B\to\infty\) and pairs
in \(\UU\) of length \(L=M_\UU(B)\). Use the notation of
\eqref{eq:test}--\eqref{eq:budget} for their associated graded models,
which still belong to \(\UU\). Put \(m=m_{X_T}\) and
\[
 W=\sum_{j=1}^{h-1}a_{i_j},\qquad
 D=h-\lgm L,\qquad E=B-1-W .
\]
Both deficits are nonnegative. Since \(\lgm L/B\to1/m\),
\(h\ge\lgm L\) tends to infinity. The inequalities
\(c_T^\circ(h-1)\le W\le B-1\) and the cost limit give
\(h/B\to1/m\), \(W/h\to m\), and \(D,E=o(h)\).

\smallskip\noindent\emph{Counting exceptional edges.}
Suppose \(j\ge2\) and \(b_j<2b_{j-1}\). The sibling degree
\(s=b_j-b_{j-1}\) is occupied. If \(s>b_{j-2}\) it lies strictly
in the gap \((b_{j-2},b_{j-1})\). Distinct such steps use distinct
gaps, so there are at most \(E\) of them. Otherwise
\(b_j\le b_{j-1}+b_{j-2}\le3b_{j-2}\).
The two consecutive terms of
\[
   D=\sum_{j=1}^h \lgm(2b_{j-1}/b_j)
\]
then sum to at least \(\lgm(4/3)\). Each term is counted at most
twice. Among edges connecting two interior positions discard all
non-doublings, all edges incident to a component wider than its
guaranteed width, and all edges whose open gap contains an occupied
degree. Let \(w\) count overwide interior components
and \(g\) count occupied gaps between successive path degrees. Then
\(w+g\le E\). Overwide positions touch at most \(2w\) edges.
An occupied gap costs at most two edges, one crossing the gap and
one charged to it by its sibling. Thus the discarded count is at most
\[
   2w+2g+\frac{2D}{\lgm(4/3)}
     \ \le\ 2E+\frac{2D}{\lgm(4/3)}=o(h).
\]
The remaining edges will be called good.

\smallskip\noindent\emph{Recovering the operations.}
For a good edge \(j\to j+1\) the families \(v_{j,u}\) and
\(v_{j+1,u}\) are bases of their components. The tests at the latter
component jointly separate it by \eqref{eq:test}, since \(j+1<h\).
Products of two basis vectors at position \(j\) vanish for mismatched
input types or requested coordinates, by the zero monomial rules.
A product with the wrong output type belongs to \(G_{b_{j+1}}\)
and vanishes under every test at \(j+1\), by the same rules. Thus
it too is zero. The matched products satisfy
\begin{equation}\label{eq:match}
 \mu_{i_j i_{j+1};u,v,w}(v_{j,v},v_{j,w})
 =\mu_{i_j i_{j+1};u,1,1}(v_{j,1},v_{j,1})=:q_{j,u}.
\end{equation}
Indeed one can take two copies of the subtree on disjoint variable
sets and change internal coordinates and requests together, before
specializing the variables. The records agree or both terms vanish.

The original sibling belongs to \(G_{b_j}\) by doubling. Expand it
in this basis. Only the coefficient \(\lambda_j\) at the requested
coordinate contributes. It is nonzero since the path value is nonzero.
Varying the output gives \(v_{j+1,u}=\lambda_j q_{j,u}\) for all \(u\).
Along a consecutive good segment rescale each basis by \(s_j\),
starting at one and setting \(s_{j+1}=s_j^2/\lambda_j\).
Equation~\eqref{eq:match} becomes exactly \eqref{eq:table}.
Truncate above the last component of the segment and retain the
components of the segment. Products between different retained
degrees fall in the empty gap just above the larger degree or above
the truncation. The retained space is a subalgebra of the quotient,
isomorphic to the indicated chain.

\smallskip\noindent\emph{Obtaining a single optimizer.}
Extend each path word arbitrarily to a two-sided sequence and average
over its \(h+1\) shifts starting at its letters. As in
Proposition~\ref{pr:profile}, a subsequential weak limit \(\nu\)
is invariant on \(X_T\), and \(W/h\to m\) makes it minimizing.
Let \(Y=\operatorname{supp}\nu\). Every fixed word \(z\in\Lang(Y)\)
has a cylinder of positive \(\nu\)-measure. Along this same
subsequence the cylinder frequencies converge, so \(z\) occurs at
least \(\delta_z h\) times in the path for some \(\delta_z>0\)
and all large \(h\). Only \(o(h)\) of these occurrences can meet a discarded edge
or either endpoint. For \(|z|\ge2\) the preceding argument gives
\(C(z)\in\UU\), since identities pass to subalgebras and quotients.
One-letter tables follow from pairs. Thus \(\CC_Y\subseteq\UU\).

Finally, containment of the \(\CC_Y\) reflects containment of the
subshifts by Lemma~\ref{lem:comb}. Applying the equivalence just proved
to a core, or to a same-rate subclass of a minimal optimizer's class,
gives the two directions of the classification.
\end{proof}

\subsection{From forbidden words to decidable parents}

A subshift is effectively closed if a c.e.\ list of words specifies it
by forbidding their occurrence anywhere. If the list is given
relative to an oracle, all the algorithms in this paragraph and the
next are relative to that oracle. For such a nonempty \(X\) put
\begin{equation}\label{eq:delay}
 T_X=\{z:\ z\text{ avoids all forbidden words announced by stage }|z|\}.
\end{equation}
Stages are computation steps. A shorter factor has faced no more
tests, so \(T_X\) is factorial and decidable. We have \(X_{T_X}=X\),
because any forbidden occurrence is detected in a sufficiently long
surrounding word. Thus \(\cP_{T_X}\) has decidable defining laws
and, by \eqref{eq:cost} and Lemma~\ref{lem:record}, computable maxima
and decidable theory over any computable field.

We use two compactness tests. Emptiness of an effectively closed
subshift is semidecidable. For a finite forbidden list, the graph
of allowed overlapping blocks of a fixed length at least the
maximum forbidden length admits a bi-infinite walk exactly when
it has a directed cycle. One can use length at least two and
overlap by one less than the block length. An empty intersection
of the decreasing finite-stage subshifts is witnessed at a finite
stage by compactness. Similarly, absence of a word is semidecidable
by imposing it at the origin and searching for a finite window with
no extension satisfying the stage constraints. If the given effectively closed subshift \(Y\) is nonempty and minimal, presence of \(z\) is also semidecidable, since
forbidding \(z\) makes \(Y\) empty exactly when \(z\in\Lang(Y)\).
This is the minimal-language principle in
\cite{Jeandel,AH}.

\begin{proposition}[Changing the basis]\label{pr:basis}
Fix a computable field \(K\) and a nonempty minimal subshift
\(Y\). The following tasks are equivalent relative to any oracle \(R\).
\begin{enumerate}[label=(\roman*)]
 \item deciding \(\Lang(Y)\),
 \item deciding \(\Id(\CC_Y)\),
 \item enumerating a polynomial basis of \(\CC_Y\) on finite models.
\end{enumerate}
\end{proposition}
\begin{proof}
The first task gives the second by the record test. The second
allows enumeration of the full multilinear basis. Given a basis
enumeration, for every \(z\) of length at least two search for a
failed law on \(C(z)\). Dovetail over laws and all tuples of
vectors over the computable field. By Lemma~\ref{lem:comb} and the
finite-model hypothesis this enumerates exactly the absent words
of these lengths, even for nonlinear laws. Enumerate absent single
letters when all their two-letter right extensions have been excluded.
This supplies a forbidden list for \(Y\). The preceding emptiness
test now enumerates the present words as well.
\end{proof}

\section{A unique core of jump degree}\label{sec:jump}

The main difficulty is to let a finite word detect an eventual halt
while keeping the parent effective. An early stage cannot safely
prohibit all marks for a computation still running. It can prohibit
two marks that are too close together. A later halt then prescribes
a sufficiently sparse periodic set of marks. Without a halt, the
possible single mark disappears from every recurrent minimal system.

\subsection{A locally readable phase}

For an integer \(\ell\ge2\) write
\(\ZZ_\ell=\varprojlim \ZZ/\ell^k\ZZ\). Primality is unnecessary.
For \(\alpha\in\ZZ_\ell\) and \(n\in\ZZ\) with \(n\ne\alpha\),
let \(v_\ell(n-\alpha)\) be the largest \(d\) for which
\(n\equiv\alpha\pmod{\ell^d}\). Define \emph{track} \(d\) to
consist of the positions of valuation \(d\). A clock has first bit
\[
   c_n=v_\ell(n-\alpha)\bmod 2 .
\]
The possible singular position \(n=\alpha\) is left free.
A phase is regular when \(\alpha\notin\ZZ\). The left shift sends
the phase to \(\alpha-1\).

\begin{lemma}\label{lem:clock}
Clock words are decidable. A clock interval of length \(\ell^{k+1}\)
determines its phase modulo \(\ell^k\) relative to its starting
position. In particular the phase map is unique and continuous.
\end{lemma}
\begin{proof}
Try all phase residues modulo \(\ell^R\) with \(\ell^R\) greater
than the proposed length. For each residue all but at most one
valuation are determined. At the remaining position either parity
is realized by refining to an arbitrarily high valuation. The
residue test is therefore exact. For the second assertion try
residues modulo \(\ell^{k+1}\). If two candidates \(\alpha_1,\alpha_2\)
differ modulo \(\ell^k\), let \(d<k\) be the valuation of their
difference. In the interval take
\(n\equiv\alpha_1+\ell^{d+1}\pmod{\ell^{d+2}}\). The two candidates
give valuations \(d+1\) and \(d\), contrary to agreement of the
clock bits. The closed clock space is obtained by projecting the
compact set of compatible pairs of phases and bit sequences.
\end{proof}

On any chosen track \(d\) we can record a c.e.\ event, possibly
relative to bits stored on other coordinates or tracks. Count stages
from one. The \emph{marker rule} for a bit \(y\) on that track is
as follows.
\begin{enumerate}[label=(\roman*)]
\item If the event has not occurred through stage \(s\), prohibit
two ones on the track at positive distance at most \(s\ell^{d+1}\).
\item If it first occurs at stage \(t\), require at all positions
of that track
\begin{equation}\label{eq:marker}
 y_n=1 \quad\Longleftrightarrow\quad
 n-\alpha\equiv\ell^d\pmod{\ell^{d+1+t}}.
\end{equation}
\end{enumerate}
The spacing \(\ell^{d+1+t}\) exceeds every earlier prohibited
distance. Without an event at most one mark survives on the whole
track. We call a configuration \emph{clean} if every track without
an event has no mark.

Suppose the oracle bits are constant data on a computable sequence
of tracks. All the rules above have c.e.\ forbidden descriptions.
For each \(d,s\) simulate the finite tree of possible oracle answers
through stage \(s\), respecting repeated queries. In a sufficiently
long interval one can identify a representative of every queried
track and decode every required residue by Lemma~\ref{lem:clock}.
For each consistent branch enumerate the words witnessing a
prohibited pair or an incorrect marker congruence. Equivalently,
try all longer windows containing the tested sites and the required
representatives. Track constancy can be enforced by excluding any
two different values at identified positions on the same track.
Excluded prefixes of the data sequence can be tested in the same
way. Every violation has a finite witness. These tests never ask
whether a still-running computation will eventually halt.

For fixed data, the clean regular configurations in our constructions
are specified by the phase alone. Every finite block in one of them
is forced by a residue modulo some \(\ell^k\), since it meets
finitely many tracks and each mark is determined by a finite
congruence or is constantly zero. It recurs in every other regular
configuration along an entire arithmetic progression of step
\(\ell^k\). The same holds in any limit by taking a subsequence
with fixed residue of the progression. Thus all clean regular
configurations for those data have a common minimal orbit closure.

\subsection{The rate chooses the data}

Fix \(a,\theta\) as in Theorem~\ref{th:sharp}. Write
\[
  1/\theta=a+\beta,\qquad 0\le\beta\le1,\qquad
  \rho(p)=\sum_{e\ge0}2^{-e-1}p_e\quad (p\in2^\NN).
\]
The real \(\beta\) is left-c.e.\ by taking reciprocals of positive
upper approximations. Choose a nonempty effectively closed set \(P\)
of data sequences on which \(\rho\) takes its minimum \(\beta\)
at a unique \(b\). For non-dyadic \(\beta\), use
\(P=\{p:\rho(p)\ge\beta\}\). Given increasing rational lower bounds
\(q_s\to\beta\), exclude precisely those prefixes detected by
\begin{equation}\label{eq:cut}
   \sum_{e<j}2^{-e-1}p_e+2^{-j}<q_s
   \quad\text{for some }s .
\end{equation}
The left side is the largest value of an extension. For dyadic
\(\beta\) take \(P=\{b\}\) with a fixed computable expansion,
using all zeros or all ones at the endpoints. The cut alone at an
interior dyadic would leave two minimizers. These choices are for
each fixed real. No algorithm recognizing dyadic equality is used.

Now take \(\ell=2\) and alphabet \(Q=\{0,1\}^3\), with letters
\((c,x,y)\) of cost \(a+x\). Let \(X\) require a clock \(c\),
the constant value \(x_n=p_e\) on track \(e\) for some \(p\in P\),
and the marker rule on track \(e\) for the event
\(\Phi_e^p(e)\) halts. At a singular position all bits are free.
The local tests give effective closedness, and any \(p\in P\)
and regular phase give a clean configuration. Let \(Y_b\) be the
minimal orbit closure of the clean regular configurations for \(b\).
We do not assume that every freely assigned singular letter belongs
to this closure.

\begin{lemma}[The minimizing support]\label{lem:unique}
The minimum invariant cost on \(X\) is \(a+\beta\). There is a
unique minimizing probability and its support is \(Y_b\).
\end{lemma}
\begin{proof}
Under any invariant probability \(\nu\), phase residues modulo
\(2^k\) are uniform, since shifting cycles them. In particular
singular phases have measure zero. Each bit \(p_e\) can be read
from a finite interval and is shift invariant. Even after restricting
\(\nu\) to the invariant event \(p_e=1\), the residue masses are
equal. Thus
\[
  \int (a+x_0)\,d\nu
  =a+\sum_{e\ge0} 2^{-e-1}\nu\{p_e=1\}
  =a+\int \rho(p)\,d\nu\ \ge\ a+\beta .
\]
An invariant probability on \(Y_b\) realizes equality by continuity
of the data bits. Equality forces \(p=b\) almost surely by uniqueness
of the minimizing expansion.

For each \(e\notin b'\) the events that a given position is marked
on track \(e\) with \(p=b\) are disjoint over all integer positions
and have equal mass. Each is null. Taking the countable union shows
that almost surely the configuration is clean and regular with data
\(b\). On regular phases it is a measurable function of the phase,
whose distribution is determined by the finite uniform residues.
This proves uniqueness. The support is a nonempty closed invariant
subset of the minimal \(Y_b\), hence equals \(Y_b\).
\end{proof}

\subsection{A single identity for each jump question}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Use \(\VV=\cP_{T_X}\) from \eqref{eq:delay}.
The signature has
\[
  \Big(\sum_i a_i\Big)\Big(\sum_i a_i^2\Big)
  =16(2a+1)\bigl(a^2+(a+1)^2\bigr)
\]
binary operations, in particular \(240\) for \(a=1\).
The parent assertions follow from Lemma~\ref{lem:record} and
Proposition~\ref{pr:profile}. Every optimizing subshift must contain
the support in Lemma~\ref{lem:unique}. Theorem~\ref{th:recovery}
therefore gives exactly one critical core \(\CC=\CC_{Y_b}\).

For each \(e\) list all words of length \(2^{e+2}\) whose first
coordinate passes the clock test and which show a mark at some
position identified as track \(e\). Call this finite computable
set \(D_e\). Recognition only needs the phase modulo \(2^{e+1}\).
Take \(f_e=\sum_{z\in D_e}p_z\) in the same named variables.
If \(e\in b'\), a clean regular configuration has periodic marks
on that track. If \(e\notin b'\), no such marked word can occur
even in its orbit closure, since the track test is local.
By \eqref{eq:comb},
\begin{equation}\label{eq:many}
  e\in b'\quad\Longleftrightarrow\quad f_e\in\nt(\CC).
\end{equation}
The map \(e\mapsto f_e\) is computable without \(b\). The potentially
long period affects where a mark occurs, but not the length of the
block needed to read its track.

For the converse, a clean configuration is computable in \(b\) at
the particular regular phase \(\alpha=-1/3\) in \(\ZZ_2\).
At \(n\in\ZZ\) put
\[
 e=v_2(3n+1),\qquad
 u=v_2(3n+1-3\cdot2^e)-e-1.
\]
The second integer inside \(v_2\) is nonzero modulo three and
divisible by \(2^{e+1}\), so \(u\) is finite and nonnegative.
By \eqref{eq:marker} the mark is present precisely when
\(\Phi_e^b(e)\) halts by stage \(u\). Scanning this configuration
enumerates \(\Lang(Y_b)\) in \(b\), since an orbit closure adds no
finite blocks. Evaluating on the corresponding finite tables
enumerates \(\nt(\CC)\) in \(b\). Compiling the search for any given
nonidentity into an oracle machine gives a many-one reduction to
\(b'\). Together with \eqref{eq:many} this proves the claimed
completeness.

The expansion \(b\) and the fixed real \(\theta\) have the same
degree by strict comparisons in the non-dyadic case and computability
in the dyadic case. Proposition~\ref{pr:basis} proves the basis
assertion. In particular \(b'\) even decides the integral list of
Lemma~\ref{lem:record}.
\end{proof}

\begin{corollary}\label{cor:second}
Without a rate name the \(0''\) bound of Theorem~\ref{th:upper}
is optimal, even for a decidable parent with a single core in the
signature with \(240\) products.
\end{corollary}
\begin{proof}
For a halting set \(H\) put \(\theta=1/(1+\rho(\mathbf1_H))\).
The sum is left-c.e.\ and is non-dyadic, since an eventually constant
expansion would make \(H\) computable. Thus \(\theta\) is right-c.e.\
of degree \(0'\). Apply Theorem~\ref{th:sharp}.
\end{proof}

The construction from a rate index is uniform on a fixed interval
under the non-dyadic promise, or with a computable expansion supplied
in the dyadic case. Also, for any c.e.\ set \(H\) one may uniformly
use \(P=\{p:p_e=1\text{ whenever }e\in H\}\). Its unique minimizer
is \(\mathbf1_H\), including when this happens to be eventually
constant. This version takes a set index as its input.

\section{Which theories can share a computable profile?}\label{sec:graph}

Fix a computable \(0<\theta\le1\). We separate the source of the
cost from the source of the information. We use the usual Cantor
space topology on complete theories, so a basic open set specifies
finitely many yes and no answers. A computable homeomorphism here
means that each direction computes output bits from the input
sequence by an oracle algorithm on its stated domain.

\begin{theorem}[Graphs of relative enumerations]\label{th:graph}
Let \(P\subseteq 2^\NN\) be nonempty and effectively closed.
Fix an oracle program which, with oracle \(p\), enumerates a set
\(W^p\subseteq\NN\). It may query both values of a bit.
There exists a decidably presented binary parent of rate \(\theta\)
whose cores are in bijection with \(p\in P\). The parent has
decidable theory over every computable field. In each such field
the map
\begin{equation}\label{eq:graph}
    p\oplus W^p\ \longmapsto\ \Id(\CC_p)
\end{equation}
is a homeomorphism from the indicated graph onto the space of all
core theories. Here the join interleaves the two characteristic
sequences. Both directions are given by uniform truth tables, so
\(\Id(\CC_p)\equiv_{\rm tt}p\oplus W^p\).
An enumeration of the nonidentities of \(\CC_p\) and the sequence
\(p\) compute one another uniformly.
The parent and every subclass of rate \(\theta\) have the exact
profile \eqref{eq:exact}. For fixed \(\theta\) the construction is
uniform in the indices of \(P\) and the program.
\end{theorem}

\subsection{The factor determining the cost}

Choose \(a\ge1\) integral with \(1/\theta=a+\beta\),
\(0\le\beta\le1\). Use the mechanical sequences
\[
  u_n(t)=\floor{t+(n+1)\beta}-\floor{t+n\beta},
  \qquad t\in[0,1),\quad n\in\ZZ ,
\]
and let \(Z\) be their closure. Give the symbol \(u\) cost \(a+u\).
The sum telescopes, and \(t=0\) gives the minimum, so the least
cost of a block of length \(n\) is \(\floor{n/\theta}\).

If \(\beta\) is rational of reduced denominator \(q\), the coding
is periodic. The discontinuities lie at multiples of \(1/q\),
and translation by \(\beta\) permutes the \(q\) half-open intervals
in one cycle. Thus \(Z\) is a single finite orbit. Choose
\(\ell=q+1\). For irrational \(\beta\) choose \(\ell=2\).
Each length-\(n\) block is realized on an interval of phases with
nonempty interior. Indeed the endpoints are the distinct residues
of \(-j\beta\) for \(0\le j\le n\), and the floor convention
introduces no new words at the endpoints. A point in the closure
has a limiting phase, obtained by a subsequence, and its block is
forced wherever the corresponding phase is interior to a coding
interval. Along any arithmetic progression of nonzero step the
phases of an irrational rotation are dense. Consequently every word
of \(Z\) occurs in every point along any prescribed progression of
step \(\ell^k\), in the sense of at least one visit. In the periodic
case this follows from coprimality.

For this fixed computable \(\theta\) the language of \(Z\) is
decidable. In the rational case list the period. Otherwise sort the
finitely many distinct computable endpoints by successive refinement
and sample an interior rational phase in each interval. All necessary
floor evaluations there avoid equality. These choices do not require
a uniform rationality test on real names.

\subsection{The factor determining the theory}

A finite oracle computation can wait for an entry time once it knows
the event occurs. A truth table must specify its queries in advance.
We therefore change the marker locations in this section. For track
\(d\) replace \(\ell^d\) on the right of \eqref{eq:marker} by
\begin{equation}\label{eq:location}
   h_d=\frac{\ell^d}{1+\ell^{d+1}},\qquad
   z_n=1\quad\Longleftrightarrow\quad
   n-\alpha\equiv h_d\pmod{\ell^{d+1+t}}.
\end{equation}
The denominator is a unit modulo every power of \(\ell\), and \(h_d\)
has valuation \(d\). The spacing, finite tests and recurrence proofs
are unchanged. The fractions separate the possible marker locations
for different sites in a finite block, as shown below.

On four letters \((c,z)\in\{0,1\}^2\) use the clock of
Lemma~\ref{lem:clock} with the chosen \(\ell\). Impose the following
rules on \(z\) for a single parameter \(p\in P\). The possible
singular position is free.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Track & Value of \(z\) at its positions\\
\midrule
\(6i\) & The data bit \(p_i\)\\
\(6i+1\) & Marker rule \eqref{eq:location} for the event \(i\in W^p\)\\
\(6i+2,\ 6i+3\) & Constant zero\\
\(6i+4,\ 6i+5\) & Constant one\\
\bottomrule
\end{tabular}
\end{center}
Call this subshift \(X_P\). It is effectively closed by the local
tests in Section~\ref{sec:jump}. Let \(Y_p\) be the common orbit
closure of its clean regular configurations at \(p\).

\begin{lemma}\label{lem:graphdata}
The minimal nonempty subshifts of \(X_P\) are exactly the \(Y_p\).
The characteristic sequence of \(\Lang(Y_p)\) and \(p\oplus W^p\)
are uniformly truth-table equivalent.
\end{lemma}
\begin{proof}
The parameter map is continuous and shift invariant, so it is
constant on a minimal subshift. On a track with no event an isolated
mark cannot occur in such a subshift. A block detecting that mark
and its track would have to recur with bounded gaps, by minimality
and compactness, yet it can occur at most once. Indeed the shifts
of any nonempty open cylinder meeting a minimal subshift cover it,
and finitely many suffice. Thus every minimal subshift consists of
clean points.

At fixed \(p\) the clean points are exactly \(Y_p\). All the clean
rules at nonsingular sites pass to limits because the sites' tracks
are locally recognizable. For the reverse inclusion consider a
block containing a singular site \(h\). First fix the phase modulo
\(\ell^R\) to preserve all other sites of this block, including any
long marker congruences. There are arbitrarily high constant tracks
of both parities for either value of \(z\). Choose \(d\ge R\)
among them to match both bits at \(h\) and take a regular phase
congruent to \(h-\ell^d\) modulo \(\ell^{d+1}\). This reproduces
the block. Blocks avoiding a singular site already follow from a
finite residue. The common closure is minimal as proved after
\eqref{eq:marker}. This proves the classification.

\smallskip\noindent\emph{A modulus determined by the block.}
For the sites \(n=0,\ldots,L-1\) of a candidate word put
\[
  A_n=\{n\}\cup\{n-h_d:d\ge0\}\ \subseteq\ \ZZ_\ell .
\]
Each set is compact since \(h_d\to0\) in \(\ZZ_\ell\). The sets
are pairwise disjoint. Indeed their rational elements belong to
disjoint real intervals \((n-1,n]\), and rationals with denominators
prime to \(\ell\) embed injectively in \(\ZZ_\ell\).
There is a computable \(R\ge1\) such that their images modulo
\(\ell^R\) are pairwise disjoint. If no such power worked, a fixed pair
would have points agreeing modulo arbitrarily large powers.
Compactness would then give a common limit along a subsequence.
Search increasing \(R\), using just \(n\) and the \(d<R\) terms
to compute each image.

\smallskip\noindent\emph{Truth tables for blocks.}
Read the data and event bits in \(p\oplus W^p\) for all relevant
tracks \(d<R\). Also read every bit of \(p\) queried on any branch
of the first \(R\) stages of the enumeration program. This tree is
finite and can be built before any answer is received. Try each
phase residue \(r\) modulo \(\ell^R\). At any site with
\(n\not\equiv r\), the valuation \(d<R\) is fixed. The clock,
data and constant tracks there are known. A marker whose first
entry has \(d+1+t\le R\) is determined by the residue. A negative
event bit forces zero.

There are two possible sources of uncertainty.
\begin{enumerate}[label=(\roman*)]
\item At a site \(n\equiv r\), all four letters are realizable by
regular refinements on the high constant tracks.
\item At a site on a positive marker track with \(d+1+t>R\),
a mark is possible only if \(r\equiv n-h_d\pmod{\ell^R}\).
If this holds, both values are possible. Exactly one lift to
modulus \(\ell^{d+1+t}\) prescribes a mark and another avoids it.
Knowing that the event occurs and has no early congruence suffices.
\end{enumerate}
Both possibilities require \(r\) in the image of \(A_n\). Hence
at most one site is unresolved, and its permitted refinements
leave every other letter fixed. Each lift admits a regular phase.
The resulting finite test is exact for the clean regular language
and hence for its closure. Even on inconsistent oracle replies one
can perform a finite Boolean test, for instance by rejecting any
detected conflict.

In the other direction, query the words of length \(\ell^{d+2}\).
Their clocks determine tracks of index \(d\). For \(d=6i\),
any allowed word of this length contains a representative carrying
\(p_i\). For \(d=6i+1\) a word showing a mark on that track exists
exactly when \(i\in W^p\). The oracle queries in both cases can all be listed in advance.
On inputs outside the language domain use a fixed default
on missing evidence. In either case the output can be the disjunction
over words exhibiting the requested bit one.
\end{proof}

\subsection{Putting the factors together}

\begin{proof}[Proof of Theorem~\ref{th:graph}]
Use the paired alphabet \((u,c,z)\) of cost \(a+u\). The decidable
factorial language \(T\) consists of equal-length pairs from
\(\Lang(Z)\) and the delayed language \(T_{X_P}\) of
\eqref{eq:delay}. In particular \(X_T=Z\times X_P\).
Only the second test is delayed.

Each \(Z\times Y_p\) is minimal. In any point of that product the
desired second block occurs along an entire progression of step
\(\ell^k\). The desired first block occurs on that
progression by coprimality or density. Thus every product word
occurs in every point. Conversely any minimal nonempty subshift of
the product projects to a minimal subshift of \(X_P\), hence lies
inside \(Z\times Y_p\) for one \(p\) and must equal that product.

Every block of length \(n\) on the first coordinate has cost within
one of \(n/\theta\), so all invariant measures have the same average
\(1/\theta\). By Theorem~\ref{th:recovery} the cores of \(\cP_T\)
are exactly \(\CC_p=\CC_{Z\times Y_p}\). The minimum interior cost
\(c^\circ(n)\) for \(T\) and for every product language is
\(\floor{n/\theta}\). The lower bound follows from the first
coordinate, and any minimizing first block extends on both sides
in \(Z\) and can be paired with a genuine second block.
For \(B>0\),
\[
   \floor{n/\theta}\le B-1
   \quad\Longleftrightarrow\quad n<\theta B,\qquad
   1+\max\{n\in\NN:n<\theta B\}=\ceil{\theta B}.
\]
Proposition~\ref{pr:profile} gives \eqref{eq:exact}, including \(B=0\)
by its separate convention. Every same-rate subclass contains a core
here by recovery and existence of a minimal subshift inside every
nonempty subshift (use compactness on nested intersections).
The profile follows by containment.

Since \(\Lang(Z)\) is decidable, the product language and
\(\Lang(Y_p)\) are uniformly truth-table equivalent by pairing and
finite projection. Both directions between product words and the
theory are also truth tables, by Lemmas~\ref{lem:record}
and~\ref{lem:comb}, using pair extensions for single letters.
Compose with Lemma~\ref{lem:graphdata}. Truth tables define total
continuous maps on the ambient Cantor spaces. Their restrictions
to the indicated spaces are mutually inverse.

For the one-sided information assertion use the regular phase
\(\alpha=1/(\ell+1)\). A site \(n\) on track \(d\) satisfies
\(n-\alpha-h_d\ne0\), since \(0<\alpha+h_d<1\) as real rationals.
Its valuation is finite and computable by clearing unit denominators.
Simulating with \(p\) through
\(\max\{0,v_\ell(n-\alpha-h_d)-d-1\}\) stages decides its clean
marker by \eqref{eq:location}. This computes a point whose blocks
enumerate the language. Pairing with \(\Lang(Z)\) and evaluating on
finite tables enumerates all nonidentities. Conversely such an
enumeration lists the occurring product words by the comb tests.
One word long enough to identify track \(6i\) supplies \(p_i\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:degrees}]
A finite nonempty family of distinct theories consists of isolated
points. By Proposition~\ref{pr:dense} each complement is c.e.\ and
a set and its complement have the same truth-table degree. Existence
of at least one core follows from Theorem~\ref{th:upper}.

Conversely, take c.e.\ representatives \(W_1,\ldots,W_m\) of the
desired degrees, allowing repetitions. In Theorem~\ref{th:graph}
use \(m\) distinct computable sequences \(p_j\) with distinct known
prefixes of a common length, for example \(0^j10^\infty\),
\(1\le j\le m\). Their finite set is effectively closed. Read the
prefix and enumerate \(W_j\) on input \(p_j\). The resulting parent
has exactly \(m\) cores with the prescribed truth-table degrees.
The same argument with representatives of Turing degrees proves
the Turing assertion. For \(m=1\), \(W_1=0'\), \(\theta=1\),
summing the combs of paired blocks that display the required marker
recovers the opening example as in \eqref{eq:many}.
\end{proof}

\clearpage
\subsection{Recognizing the space of possible answers}

A set of binary sequences is effectively \(G_\delta\), or
\(\Pi^0_2\), if it is an intersection of uniformly effectively open
sets. We call it complete when every such set is its inverse image
under a total computable map on Cantor space. This question concerns
membership of a proposed \emph{theory} in the set of answers for a
fixed parent.

\begin{corollary}\label{cor:top}
At every fixed computable \(0<\theta\le1\), over every computable
field, there exists a decidable parent with profile \eqref{eq:exact}
whose set of core theories is \(\Pi^0_2\)-complete and not \(F_\sigma\).
\end{corollary}
\begin{proof}
Write \(F,G\) for the total truth-table maps in the forward and
reverse directions in Theorem~\ref{th:graph}, and \(\Gamma\) for
the graph of \(p\mapsto W^p\) on \(P\). This graph is effectively
\(G_\delta\). For each claimed positive event require an enumeration
witness, and for each negative one exclude every finite witness.
These are open and closed requirements respectively, and membership
in \(P\) is effectively closed. The image is precisely
\[
     \{x:G(x)\in\Gamma,\ F(G(x))=x\}.
\]
This proves the upper bound for these examples even without a field
feasibility algorithm.

Take \(P=2^\NN\) and enumerate \(i\) in \(W^p\) whenever a one is
found at some position \(j\ge i\) of \(p\). Write \(I\) for the
sequences with infinitely many ones and let \(s(p)=p\oplus1^\infty\).
Then \(s(p)\in\Gamma\) exactly for \(p\in I\). On the dense set \(I\)
we have \(G(F(s(p)))=s(p)\). By continuity this equality holds for
every \(p\). Thus \(F(s(p))\) is a core theory exactly for \(p\in I\).

For completeness, given uniformly effectively open sets \(U_j\),
at stage \(s\) compute the largest \(k\le s\) for which membership
of the input in all \(U_j\), \(j<k\), has been witnessed by stage
\(s\). Output a one when this number increases and a zero otherwise.
The resulting sequence lies in \(I\) exactly for inputs in
\(\bigcap_j U_j\). Finally \(I\) is not \(F_\sigma\). Every closed
subset of \(I\) has empty interior, while the complement of \(I\)
is countable. A countable closed cover of \(I\) by subsets of \(I\)
would contradict the Baire category theorem in Cantor space.
The continuous inverse image above proves the last assertion.
\end{proof}

In this example every \(W^p\) is either finite or all of \(\NN\).
Hence each core has the degree of its parameter, although the
correct list of event answers cannot be supplied continuously from
the parameter alone. Indeed the answer for event zero distinguishes
the all-zero sequence from every sequence containing a one.
This separates the cost of a single selection
from the complexity of recognizing all possible answers.
\clearpage
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}